\documentclass[11pt,letterpaper]{amsart}

\usepackage[textwidth=463pt,textheight=655pt,left=77bp,top=85.2bp]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,tikz}
\usetikzlibrary{calc}
\usepackage{url}
\definecolor{adblue}{rgb}{0,0,0.7}
\definecolor{adpurple}{rgb}{0.36,0,0.36}
\usepackage[colorlinks=true,linkcolor=adblue,citecolor=adblue,
 urlcolor=adpurple]{hyperref}
\hypersetup{pdftitle={Counting reduced decompositions is \#P-complete},
 pdfauthor={Igor Pak}}

\numberwithin{equation}{section}
\numberwithin{figure}{section}
\newtheoremstyle{adplain}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\itshape}{}{\bfseries}{.}{.5em}
 {\thmname{#1}\thmnumber{ #2}\thmnote{ \textnormal{(\textcolor{adblue}{#3})}}}
\theoremstyle{adplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\Red}{Red}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\newcommand{\PP}{\mathsf{\#P}}
\newcommand{\CC}{\mathbb C}
\newcommand{\rev}[1]{\overleftarrow{#1}}
\newcommand{\ts}{\hskip.03cm}

\newcommand{\NN}{\mathbb Z_{>0}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\ct}{\operatorname{ct}}
\allowdisplaybreaks[2]

\title[Counting reduced decompositions]{Counting reduced decompositions is \texorpdfstring{$\PP$}{\#P}-complete}
\author{Igor Pak}
\date{December 1, 2026. Revised December 29, 2026}

\definecolor{ink}{RGB}{24,52,70}
\definecolor{terra}{RGB}{222,119,67}
\definecolor{water}{RGB}{140,203,210}

\newcommand{\hexagon}[2]{%
  \begin{scope}[shift={#1},yshift=#2cm]
  \coordinate (O) at (0,0);
  \coordinate (A) at (-54:1);
  \coordinate (B) at (-18:1);
  \coordinate (C) at (54:1);
  \coordinate (AB) at ($(A)+(B)$);
  \coordinate (BC) at ($(B)+(C)$);
  \coordinate (S) at ($(AB)+(C)$);
  \draw[fill=terra!76] (O)--(A)--(AB)--(B)--cycle;
  \draw[fill=terra!95] (B)--(AB)--(S)--(BC)--cycle;
  \draw[fill=terra!60] (O)--(B)--(BC)--(C)--cycle;
  \end{scope}}
\newcommand{\striptiles}[2]{%
  \begin{scope}[yshift=#1cm]
  \coordinate (tip) at (0,0);
  \foreach \ang in {#2}{
    \coordinate (next) at ($(tip)+(\ang:1)$);
    \draw[fill=water!65] (tip)--(next)--++(0,1)--($(tip)+(0,1)$)--cycle;
    \coordinate (tip) at (next);
  }
  \end{scope}}
\newcommand{\twobands}[5]{%
  \begin{tikzpicture}[scale=.85,draw=ink,line join=round,line width=.48pt]
    \coordinate (start) at (0,0);
    \coordinate (mid) at ($(-54:1)+(-18:1)+(54:1)$);
    \hexagon{(start)}{#1}
    \hexagon{(mid)}{#2}
    \striptiles{0}{#3}
    \striptiles{1}{#4}
    \node[font=\small] at (2.1266,-1.82) {#5};
  \end{tikzpicture}}

\begin{document}

\begin{abstract}
We prove that counting reduced decompositions of a permutation is
$\PP$-complete under polynomial-time Turing reductions, even for
$4321$-avoiding permutations given in one-line notation.
We recover rectangular Kostka numbers by adding full columns
to a Rothe diagram and interpolating the resulting reduced-word counts.
As an application, we prove that counting rhombus tilings of centrally
symmetric polygons is $\PP$-complete.  Four fixed edge directions suffice,
or just the two unmarked Penrose rhombi if rotations are allowed.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Reduced decompositions}
Let $S_n$ be the symmetric group on $[n]=\{1,\ldots,n\}$, and let
$s_i=(i,i+1)$ for $1\le i<n$.  For $w\in S_n$, denote by $\inv(w)$
the number of inversions, i.e., pairs $i<j$ with $w(i)>w(j)$.
A \emph{reduced decomposition} of $w$ is a factorization
\[
 w\,=\,s_{a_1}\cdots s_{a_d}\,,\qquad d\,=\,\inv(w)\ts.
\]
The sequence $(a_1,\ldots,a_d)$ is a \emph{reduced word} for~$w$.
Write $\Red(w)$ for the set of reduced words and let $r(w)=|\Red(w)|$.
Equivalently, $r(w)$ counts the shortest ways to sort
$(w(1),\ldots,w(n))$ by adjacent interchanges.  Indeed, right multiplication
by $s_i$ interchanges positions $i$ and $i+1$, so the sorting sequence
reads the reduced word backwards.

Throughout the paper, permutations are given in one-line notation.
We use deterministic polynomial-time Turing reductions, allowing
polynomially many exact oracle queries.  A permutation is $321$-avoiding
if it has no decreasing subsequence of length three, and $4321$-avoiding
if it has none of length four.

We need only the following family of permutations.  Let $q\ge1$ and
$m\ge0$ be integers, and let $\mu=(\mu_1,\ldots,\mu_q)$ be a sequence
of integers with $\mu_1\ge\cdots\ge\mu_q\ge1$.  Set
\[
 d=\sum_{i=1}^q\mu_i\,,\qquad t_0=0\,,\qquad
 t_i=\sum_{j=1}^i(\mu_j+1)\,,\qquad n=t_q=d+q\ts.
\]
For $1\le i\le q$, form a block $B_i$ of $\mu_i+1$ consecutive integers
with the largest first and the others in increasing order, i.e.,
\begin{equation}\label{eq:introblocks}
 B_i\,=\,(m+t_i,\,m+t_{i-1}+1,\ldots,m+t_i-1)\ts.
\end{equation}
Concatenate these blocks and append the $m$ smallest entries to obtain
\begin{equation}\label{eq:introfamily}
 W_{\mu,m}\,=\,(B_1,\ldots,B_q,1,\ldots,m)\,\in\,S_{n+m}\ts.
\end{equation}
For example, $W_{(2,2),2}=(5,3,4,\,8,6,7,\,1,2)$.
Since every entry of $B_i$ is smaller than every entry of $B_{i+1}$,
a decreasing subsequence uses at most two entries from a single $B_i$
and at most one from the final block.  Thus $W_{\mu,m}$ is $4321$-avoiding.

\begin{theorem}\label{thm:main}
Computing $r(w)$ is $\PP$-complete, even for the permutations
$W_{\mu,m}$ in~\eqref{eq:introfamily}.  In particular, computing $r(w)$
is $\PP$-complete for $4321$-avoiding permutations.
\end{theorem}

This proves the conjecture of Dittmer and Pak~\cite[$\S\ts 8.5$]{DP18},
restated in~\cite[$\S\ts 13.4$, (9)]{Pak24}.
For $321$-avoiding permutations, Billey, Jockusch and Stanley
\cite[Cor.\ts2.1]{BJS93} identify reduced words with standard Young
tableaux of a skew shape.  The determinantal formula for their number
gives a polynomial-time algorithm~\cite[Ch.\ts7]{Sta99}.
Thus allowing decreasing subsequences of length three already gives
$\PP$-completeness.

\subsection{Rhombus tilings}
Fix four pairwise nonparallel unit vectors in the plane with real
algebraic coordinates.  Let $T$ consist of the six rhombi spanned by
pairs of these vectors.  We tile by translates of elements of~$T$.
The input is a simple polygon $Q$ given by its boundary word of unit
steps, so its side lengths are integers in unary.  We count all tilings
of~$Q$, whether or not the tilings themselves are centrally symmetric.

\begin{theorem}\label{thm:tiles}
For every such set $T$, counting tilings of centrally symmetric polygons
by $T$ is $\PP$-complete.  If rotations are allowed, counting tilings
of these polygons by the two unit rhombi with acute angles $36^\circ$
and $72^\circ$ is $\PP$-complete.
\end{theorem}

This proves the conjecture in~\cite[$\S\ts 13.5$, (7)]{Pak24}.
The polygons in the reduction are tileable and need not be convex.
The two rhombi in the second assertion are the Penrose rhombi without
markings or matching rules.  In this case we measure the directions
of the boundary steps in multiples of $36^\circ$ from the first step.

\subsection{Background and proof ideas}
Stanley~\cite{Sta84} introduced symmetric functions that encode the numbers
$r(w)$.  Edelman--Greene insertion~\cite{EG87} gives a combinatorial
interpretation of their Schur coefficients.  Fomin and Stanley~\cite{FS94}
used the nilCoxeter algebra.  Little~\cite{Lit02,Lit03}
gave a bijective proof of the transition rule of Lascoux and
Sch\"utzenberger~\cite{LS85} for reduced words.
See Garsia~\cite{Gar02} for an account of these developments and
Monical, Pankow and Yong~\cite{MPY22} for computational aspects.

Our starting point is the $\PP$-completeness of computing rectangular
Kostka numbers with unary input, proved independently by
Panova~\cite{Pan26} and by Liu and Meng~\cite{LM26}.
In~$\S$\ref{sec:symmetric}
we realize $K_{\lambda\mu}$ as a Schur coefficient of the Stanley
symmetric function of $W_{\mu,0}$.  Passing to $W_{\mu,m}$ adds $m$
full columns to its Rothe diagram.  This shifts every indexing partition
by the same rectangle (Lemma~\ref{lem:shift}).  After normalization,
the numbers $r(W_{\mu,m})$ give values of a single polynomial.
For each rectangle $R$ of size $d$, evaluation at a suitable integer
isolates $K_{R\mu}$ (Lemma~\ref{lem:selector}).

Elnitsky~\cite{Eln97} related rhombus tilings to commutation classes of
reduced words.  Destainville, Mosseri and Bailly~\cite[$\S\ts 3$ and
App.~B]{DMB01} related counting polynomials for octagons to sorting
sequences.  In~$\S$\ref{sec:tiles}, we encode a $4321$-avoiding permutation
in two boundary paths with three edge directions.  Varying the length
of the sides in a fourth direction gives a polynomial whose leading
coefficient recovers the number of individual reduced words.

\section{Symmetric functions and reduced words}\label{sec:symmetric}

A \emph{partition} $\lambda=(\lambda_1,\ldots,\lambda_\ell)$ of $d$,
written $\lambda\vdash d$, is a weakly decreasing sequence of positive
integers with sum $|\lambda|=d$.  We identify $\lambda$ with its Young
diagram of cells $(i,j)$, where $1\le i\le\ell$ and $1\le j\le\lambda_i$.
The \emph{content} of a cell $u=(i,j)$ is $\ct(u)=j-i$.  Its
\emph{hook length} $h_\lambda(u)$ is one plus the number of cells
strictly to its right in the same row or strictly below it in the same column.

Let $s_\lambda$ be the Schur function and $h_a=s_{(a)}$ the complete
homogeneous symmetric function of degree~$a$.  For $\mu=(\mu_1,\ldots,\mu_q)
\vdash d$, the \emph{Kostka number} $K_{\lambda\mu}$ counts fillings of
$\lambda$ with $\mu_i$ copies of~$i$, weakly increasing along rows and
strictly increasing down columns.  The Pieri rule gives
\begin{equation}\label{eq:kostka}
 h_{\mu_1}\cdots h_{\mu_q}
 \,=\,\sum_{\lambda\vdash d} K_{\lambda\mu}\,s_\lambda\ts.
\end{equation}
When $\mu=(1^d)$, these fillings are the \emph{standard Young tableaux}
of shape $\lambda$.  Write $f^\lambda$ for their number.  We use the
hook-length and hook-content formulas
\begin{equation}\label{eq:hooks}
 f^\lambda\,=\,\frac{d!}{\prod_{u\in\lambda}h_\lambda(u)}\,,
 \qquad
 s_\lambda(1^n)\,=\,\prod_{u\in\lambda}\frac{n+\ct(u)}{h_\lambda(u)}\ts,
\end{equation}
where $1^n$ denotes $n$ variables set equal to one.
See~\cite[Ch.\ts7]{Sta99} for these identities.

For $w\in S_n$ with $\inv(w)=d$, we define the Stanley symmetric function by
\begin{equation}\label{eq:stanleydef}
 F_w(x)\,=\,\sum_{(a_1,\ldots,a_d)\in\Red(w)}
 \ \sum_{\substack{1\le i_1\le\cdots\le i_d\\
                   i_j<i_{j+1}\text{ if }a_j<a_{j+1}}}
 x_{i_1}\cdots x_{i_d}\ts.
\end{equation}
By~\cite{Sta84,EG87}, $F_w$ is symmetric and Schur-positive.  Write
\begin{equation}\label{eq:stanley}
 F_w\,=\,\sum_{\lambda\vdash d} a_{w,\lambda}\,s_\lambda\ts.
\end{equation}
Taking the coefficient of $x_1\cdots x_d$ on both sides gives
\begin{equation}\label{eq:red-schur}
 r(w)\,=\,\sum_{\lambda\vdash d}a_{w,\lambda}\,f^\lambda\ts.
\end{equation}

For $u\in S_a$ and $v\in S_b$, define their direct sum by
\[
 u\oplus v\,=\,(u(1),\ldots,u(a),a+v(1),\ldots,a+v(b))\ts.
\]
No inversion of $u\oplus v$ involves both blocks.  Thus its reduced
words are precisely the shuffles of a reduced word of $u$ with a reduced
word of $v$ shifted by~$a$.  It follows that $F_{u\oplus v}=F_uF_v$.
Indeed, when merging the two index sequences in~\eqref{eq:stanleydef},
place the letters of the second word first at each tie.  This is forced
since letters with equal indices must be decreasing.

For $v_a=(a+1,1,\ldots,a)\in S_{a+1}$, the unique reduced word is
$(a,a-1,\ldots,1)$, so $F_{v_a}=h_a$.  By~\eqref{eq:kostka}, the permutation
\begin{equation}\label{eq:wmu}
 w_\mu\,=\,v_{\mu_1}\oplus\cdots\oplus v_{\mu_q}
 \,=\, W_{\mu,0}\,\in S_{d+q}
\end{equation}
satisfies
\begin{equation}\label{eq:source}
 \inv(w_\mu)\,=\,d\,,\qquad
 F_{w_\mu}\,=\,\sum_{\lambda\vdash d}K_{\lambda\mu}\,s_\lambda\ts.
\end{equation}

\section{Adding full columns to a Rothe diagram}\label{sec:shift}

For $w\in S_n$ and $m\ge0$, let
\begin{equation}\label{eq:padding}
 W_m\,=\,w\ominus\id_m
 \,:=\,\bigl(m+w(1),\ldots,m+w(n),1,\ldots,m\bigr)\ts.
\end{equation}
Then $\inv(W_m)=\inv(w)+nm$, and $W_m=W_{\mu,m}$ when $w=w_\mu$.
For a partition $\lambda$ with at most $n$ parts, append zeros as needed
and write $\lambda+(m^n)=(\lambda_1+m,\ldots,\lambda_n+m)$.

\begin{lemma}\label{lem:shift}
Let $w\in S_n$ and $F_w=\sum_\lambda a_{w,\lambda}s_\lambda$.  Then
\begin{equation}\label{eq:shift}
 F_{W_m}\,=\,\sum_\lambda a_{w,\lambda}\,s_{\lambda+(m^n)}\,,
 \qquad
 r(W_m)\,=\,\sum_\lambda a_{w,\lambda}\,f^{\lambda+(m^n)}\ts.
\end{equation}
\end{lemma}

\begin{proof}
The \emph{Rothe diagram} of $w$ is
$D(w)=\{(i,w(j)):i<j,\,w(i)>w(j)\}$.  By~\eqref{eq:padding},
\begin{equation}\label{eq:diagram}
 D(W_m)\,=\,([n]\times[m])\,\cup\,
       \{(i,m+j):(i,j)\in D(w)\}\ts.
\end{equation}
Thus $D(W_m)$ is obtained from $D(w)$ by adjoining $m$ full columns
of height $n$ on the left.

We recall the polynomial realization of the Schur module of a diagram~$D$
with at most $n$ rows.  Let $C_j\subseteq[n]$ be the set of row indices
in column~$j$.  For a generic $k\times n$ matrix $Z$, let $M_D(k)$ be
the span over $\CC$ of the products of minors
\[
 \prod_j\det Z[I_j,C_j]\,,\qquad I_j\subseteq[k]\,,\quad |I_j|=|C_j|\ts.
\]
For row~$i$ of $D$, the variables $Z_{1i},\ldots,Z_{ki}$ span a copy
of the natural $\GL_k$-module $\CC^k$.  The determinants antisymmetrize
the entries in each column of~$D$, and multiplication symmetrizes those
in each row.
For $D=D(w)$, the $\GL_k$-character of this module is
$F_w(x_1,\ldots,x_k)$, by Kra\'skiewicz and Reiner--Shimozono
\cite{Kra95,RS95}.  See also~\cite[Ex.\nobreak\ts1.5(c)]{Paw23}.

Take $k=n$.  Each full column contributes the same factor $\det Z$,
since $I_j=C_j=[n]$.  Hence
\[
 M_{D(W_m)}(n)\,=\,(\det Z)^m\,M_{D(w)}(n)\ts.
\]
Multiplication by $(\det Z)^m$ is injective and multiplies the character
by $(x_1\cdots x_n)^m$.  Now use
\[
 (x_1\cdots x_n)^m\,s_\lambda(x_1,\ldots,x_n)
 \,=\,s_{\lambda+(m^n)}(x_1,\ldots,x_n)\ts.
\]
This proves the first identity in~\eqref{eq:shift} in $n$ variables.

To see that $n$ variables suffice, let $r_i$ be the number of cells in
row~$i$ of~$D$.  For every $k$, the module $M_D(k)$ lies in
$\bigotimes_{i=1}^n\Sym^{r_i}\CC^k$.  By the Pieri rule, all Schur
constituents have at most $n$ rows.  This applies to both diagrams
in~\eqref{eq:diagram}, proving the symmetric function identity.
The second identity follows from~\eqref{eq:red-schur}.
\end{proof}

\section{Recovering a rectangular coefficient}\label{sec:recovery}

Fix $w\in S_n$ with $n>d=\inv(w)>0$, and write $a_\lambda=a_{w,\lambda}$
in~\eqref{eq:stanley}.  For $\lambda\vdash d$, let
\[
 C_\lambda(z)\,=\,\prod_{(i,j)\in\lambda}(z+j-i)\ts.
\]
We first normalize the tableau counts in~\eqref{eq:shift}.  We claim that
\begin{equation}\label{eq:dimensionratio}
 \frac{(nm)!}{(nm+d)!}\,
 \frac{f^{\lambda+(m^n)}}{f^{(m^n)}}
 \,=\,\frac{s_\lambda(1^n)}{C_\lambda(n+m)}\ts,
\end{equation}
where $f^{(0^n)}=1$.  Indeed, the cells to the right of the rectangle
$(m^n)$ retain their hook lengths in $\lambda$.  Inside the rectangle,
each hook length in row~$i$ increases by $\lambda_i$.  The ratio of the
old and new hook products in this row is
\[
 \prod_{k=1}^m\frac{n-i+k}{n-i+k+\lambda_i}
 \,=\,\prod_{j=1}^{\lambda_i}\frac{n-i+j}{n+m-i+j}\ts.
\]
Multiplying over the rows and applying~\eqref{eq:hooks}
gives~\eqref{eq:dimensionratio}.

Define the rational function
\begin{equation}\label{eq:Q}
 Q(z)\,=\,\sum_{\lambda\vdash d}a_\lambda\,
          \frac{s_\lambda(1^n)}{C_\lambda(z)}\ts.
\end{equation}
By Lemma~\ref{lem:shift} and~\eqref{eq:dimensionratio}, for every $m\ge0$,
\begin{equation}\label{eq:oraclevalues}
 Q(n+m)\,=\,\frac{(nm)!\,r(W_m)}{(nm+d)!\,f^{(m^n)}}\ts.
\end{equation}
The hook-length formula gives $f^{(m^n)}$, so one query to $r$ suffices
to compute each of these values.

To clear the denominators in~\eqref{eq:Q}, consider the Young diagram
\begin{equation}\label{eq:universal}
 U_d\,=\,\{(i,j)\in\NN^2:ij\le d\}\,,\qquad
 M\,=\,|U_d|\,=\,\sum_{i=1}^d\left\lfloor\frac di\right\rfloor\ts.
\end{equation}
Every $\lambda\vdash d$ is contained in $U_d$, since a cell $(i,j)$
in $\lambda$ forces the whole $i\times j$ rectangle to lie in $\lambda$.
Let
\[
 A_d(z)\,=\,\prod_{(i,j)\in U_d}(z+j-i)\,,\qquad
 P(z)\,=\,A_d(z)\,Q(z)\ts.
\]
Then $P$ is a polynomial of degree at most $M-d$.  More precisely,
\begin{equation}\label{eq:Psum}
 P(z)\,=\,\sum_{\lambda\vdash d}a_\lambda\,s_\lambda(1^n)
           \prod_{(i,j)\in U_d\setminus\lambda}(z+j-i)\ts.
\end{equation}

\begin{lemma}\label{lem:selector}
Let $R=(a^b)$ be a rectangle of size $ab=d$, and let $z_0=b-a$.  Then
\begin{equation}\label{eq:selector}
 a_R\,=\,\frac{P(z_0)}{s_R(1^n)\,B_R}\,,\qquad
 B_R\,=\,\prod_{(i,j)\in U_d\setminus R}(b-a+j-i)\,\ne\,0\ts.
\end{equation}
\end{lemma}

\begin{proof}
The only partition of $d$ containing the cell $(b,a)$ is $R$.
For every $\lambda\ne R$, the product in~\eqref{eq:Psum} therefore
contains the factor $z+a-b$, which vanishes at $z_0$.

On the other hand, every cell of $U_d$ with content $a-b$ belongs to $R$.
Indeed, a cell outside $R$ on this diagonal would have $i>b$ and $j>a$,
contradicting $ij\le d$.  Thus $B_R\ne0$.  Also $s_R(1^n)>0$ since $n>d$.
Evaluating~\eqref{eq:Psum} at $z_0$ gives~\eqref{eq:selector}.
\end{proof}

\begin{proposition}\label{prop:recovery}
For $w\in S_n$ with $n>d=\inv(w)>0$, all rectangular coefficients
$[s_R]F_w$ can be computed in polynomial time from the $M-d+1$ values
$r(W_m)$, where $0\le m\le M-d$.
\end{proposition}

\begin{proof}
Put $D=M-d$.  For $m=0,\ldots,D$, compute
\[
 P(n+m)\,=\,A_d(n+m)\,\frac{(nm)!\,r(W_m)}{(nm+d)!\,f^{(m^n)}}
\]
by~\eqref{eq:oraclevalues}.  These values determine $P$.  For each
rectangle $R=(a^b)$ of size $d$, use Lagrange interpolation
\begin{equation}\label{eq:lagrange}
 P(z_0)\,=\,\sum_{m=0}^{D} P(n+m)
          \prod_{\substack{0\le j\le D\\ j\ne m}}
                \frac{z_0-n-j}{m-j}\ts,
 \qquad z_0=b-a\ts,
\end{equation}
and apply Lemma~\ref{lem:selector}.

Since $M\le d(1+\log d)$, all factorial arguments and the number of
factors in each product are polynomially bounded in~$n$.
Also $r(W_m)\le(n+m-1)^{d+nm}$.  Thus every sample has polynomial
bit length.  Each term in~\eqref{eq:lagrange} is a product of polynomially
many such fractions.  Even the product of the denominators of all terms
has polynomial bit length, so exact rational arithmetic takes polynomial time.
\end{proof}

\section{Counting reduced decompositions}\label{sec:hardness}

\begin{theorem}[Panova {\cite[Thm.\ts5.2]{Pan26}},
Liu and Meng {\cite[Cor.\ts22]{LM26}}]\label{thm:kostka}
Computing $K_{R\mu}$ is $\PP$-complete when $R$ is a rectangle and
both partitions are given in unary.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $R$ and $\mu=(\mu_1,\ldots,\mu_q)$ be as in
Theorem~\ref{thm:kostka}, with $|R|=|\mu|=d>0$.  By~\eqref{eq:source},
\[
 K_{R\mu}\,=\,[s_R]F_{w_\mu}\,,\qquad w_\mu\in S_n\,,\quad n=d+q\ts.
\]
Since $d<n\le2d$, Proposition~\ref{prop:recovery} recovers $K_{R\mu}$
using only the permutations $W_{\mu,m}$ in~\eqref{eq:introfamily}, with
\[
 0\le m\le M-d\,=\,\sum_{i=2}^d\left\lfloor\frac di\right\rfloor\ts.
\]
This gives $O(d\log(2d))$ queries, each on a $4321$-avoiding permutation
with $O(d\log(2d))$ entries.  The reduction is polynomial in the unary
input size.

For membership in $\PP$, compute $\inv(w)$, guess a word of this length
in adjacent transpositions, and check that its product is~$w$.
There are at most $\binom n2$ letters for $w\in S_n$, and a fixed-width
encoding gives one accepting computation per reduced word.

Both restrictions are testable in polynomial time.  For $4321$-avoidance,
check all quadruples.  For~\eqref{eq:introfamily}, try each possible
length~$m$ of the suffix $(1,\ldots,m)$.  The first entry of each block
determines its length by~\eqref{eq:introblocks}.  Check the entries of
the blocks and verify that their lengths are weakly decreasing and at
least two.
\end{proof}

\begin{remark}
For any nonidentity permutation $w$, one can append fixed points until
$n>\inv(w)$.  This leaves $F_w$ unchanged by the direct sum identity
in~$\S$\ref{sec:symmetric}.  Thus Proposition~\ref{prop:recovery} applies
to arbitrary permutations with positive inversion number.
\end{remark}

\subsection{An example}
Take $\mu=(2,2)$ and $R=(2,2)$.  Then $d=4$, $w_\mu=312645\in S_6$,
and $U_4=(4,2,1,1)$ has $M=8$ cells.  The five queries give
\[
\begin{array}{c|r|r}
 m&r(W_{\mu,m})&P(6+m)\\ \hline
 0&6&272160\\
 1&701&588840\\
 2&482118&1112580\\
 3&819300482&1915704\\
 4&2454913941480&3081120
\end{array}
\]
Here $A_4(z)=z^8-14z^6+49z^4-36z^2$, and interpolation gives
\[
 P(z)\,=\,441z^4-1176z^3-1869z^2+3024z+3780\ts.
\]
Since $z_0=0$, $s_{(2,2)}(1^6)=105$ and $B_{(2,2)}=36$,
formula~\eqref{eq:selector} gives
\[
 K_{(2,2),(2,2)}\,=\,\frac{3780}{105\cdot36}\,=\,1\ts.
\]
For $\mu=(1,1,1,1)$, the same computation gives $P(0)=24192$ and
$s_{(2,2)}(1^8)=336$, so $K_{(2,2),(1,1,1,1)}=24192/(336\cdot36)=2$.

\section{Counting rhombus tilings}\label{sec:tiles}

We now prove Theorem~\ref{thm:tiles}.  For a $4321$-avoiding permutation
$w\in S_n$ with $d=\inv(w)$, we construct centrally symmetric polygons
$Q_t$, $t\ge1$.  Let $N_w(t)$ denote the number of tilings of $Q_t$ by~$T$.
The main identity is
\begin{equation}\label{eq:difference}
 \Delta^{2d}N_w(1)\,=\,\binom{2d}{d}\,r(w)^2\ts,
 \qquad \Delta f(t)\,=\,f(t+1)-f(t)\ts.
\end{equation}
The square comes from imposing central symmetry on the polygon.
The finite difference separates the individual sorting sequences.

\subsection{Two words on three letters}
Color $w(i)$ by the length of a longest decreasing subsequence ending at
$w(i)$.  The colors belong to $\{1,2,3\}$.  Let $U$ be the word of colors
in the original order, and $V$ the word obtained by sorting the entries
with their colors attached.  A \emph{move} interchanges adjacent letters
$ij\mapsto ji$ with $i<j$.

There are exactly $r(w)$ sequences of moves from $U$ to $V$.
Indeed, the colors of an inversion are strictly increasing, since a
decreasing subsequence ending at its first entry can be extended by the
second.  Thus each shortest sorting sequence gives a sequence of moves.
Conversely, label the occurrences in $U$ by the entries of~$w$.  Equal
colors never interchange, so the labels in $V$ must be in sorted order.
Two labels can cross at most once.  Hence every sequence of moves from
$U$ to $V$ interchanges precisely the inverted pairs, once each.

Write $\rev{U}$ for the reversal of $U$, and put
\[
 L\,=\,U\,\rev{V}\,,\qquad H\,=\,V\,\rev{U}\,=\,\rev{L}\ts.
\]
Give all occurrences in $L$ distinct labels.  The first halves of $L$
and $H$ have the same number of occurrences of each color.  Since the
order within each color is preserved, every label finishes in its original
half.  Two labels from different halves therefore never cross.
Reversing both the words and the order of the moves gives a bijection
between sequences from $U$ to $V$ and sequences from $\rev{V}$ to $\rev{U}$.
The two sequences can be shuffled arbitrarily.  Thus every sequence
from $L$ to $H$ has length $2d$, and their number is
\begin{equation}\label{eq:shuffle}
 \binom{2d}{d}\,r(w)^2\ts.
\end{equation}

For example, when $w=321$ we have $U=123$ and $V=321$.  Either first
move forces the next two.  Hence there are $\binom63\cdot2^2=80$ sequences
from $123123$ to $321321$.

\subsection{The polygon and its strips}
Choose coordinates so that the fourth direction is vertical.  Take the
other three unit vectors $v_1,v_2,v_3$ pointing to the right, in increasing
order of slope.  Read a word as a path with steps $v_i$.  A move raises
the path by one rhombus.  Thus $H$ lies weakly above $L$ when both start
at the origin.

For an integer $t\ge1$, translate $H$ upwards by $t$ and join corresponding
endpoints of the paths by vertical segments.  The resulting polygon $Q_t$
is simple, since the two paths are strictly separated.  As $H=\rev{L}$,
a half-turn interchanges them.  In particular, $Q_t$ is centrally symmetric.
Following any sequence of moves from $L$ to $H$ and adding $t$ layers of
rhombi above $H$ gives a tiling of~$Q_t$.

Every tiling is edge-to-edge.  Indeed, take a maximal straight segment
in the union of the tile edges.  On either side of its line the segment
is partitioned into unit tile edges and whole polygon sides where the
exterior lies on that side.  All lengths are integers, so the unit
subdivisions on the two sides agree.

Starting at a unit edge on the left side, cross the incident rhombus to
its opposite vertical edge and continue in this way.  The horizontal
coordinate strictly increases, so this \emph{strip} ends on the right.
Tracing backwards shows that the $t$ strips exhaust the tiles with a
vertical edge.  Each strip lies between a path and its unit vertical
translate, with one tile per step of the path.

The strips run across $Q_t$ in order, leaving $t+1$ gaps, including those
below the first strip and above the last.  A gap can be disconnected.
It is empty if its bounding paths coincide everywhere
(see Figure~\ref{fig:gaps}).

\begin{figure}[htbp]
\centering
\hfill
\twobands{1}{2}{-54,-18,54,-54,-18,54}{54,-18,-54,-54,-18,54}{Bottom gap empty}\hfill
\twobands{0}{2}{54,-18,-54,-54,-18,54}{54,-18,-54,-54,-18,54}{Middle gap empty}\hfill
\twobands{0}{1}{54,-18,-54,-54,-18,54}{54,-18,-54,54,-18,-54}{Top gap empty}\hfill\null
\caption{Three tilings of $Q_2$ for $w=321$.  The two orange
gaps keep their order as the empty gap moves past the blue strips.}
\label{fig:gaps}
\end{figure}

\subsection{The tiling polynomial}
We first show that every tiling of $Q_t$ has exactly $2d$ tiles outside
the strips.  Assign new vectors to the directed edges by
\[
 v_1\mapsto(1,0)\,,\qquad v_2\mapsto(1,1)\,,\qquad
 v_3\mapsto(0,1)\,,\qquad v_4\mapsto(0,0)\ts,
\]
where $v_4$ points upwards.  Negate the vectors on reversed edges.
The sum around each tile is zero, so summing along paths from a fixed
vertex gives well-defined coordinates, since $Q_t$ is simply connected.

In these coordinates each tile in a strip has signed area zero.
Every other tile has signed area one, since the determinant of the new
vectors for $v_i,v_j$ is one whenever $1\le i<j\le3$.
The sum of the signed areas depends only on the boundary, as the
contributions of interior edges cancel.  The tiling constructed from a
sequence of moves has $2d$ tiles outside the strips, proving the claim.

Translate each gap down by the number of strips below it.  The top
path of one gap now coincides with the bottom path of the next.
Discard the empty gaps.  Let $a_j$ count the resulting lists of $j$
tiled nonempty gaps.  More precisely, a list is given by paths
\[
 L=P_0\le P_1\le\cdots\le P_j=H
\]
ordered by height, with consecutive paths distinct, together with a
tiling of each region between consecutive paths by rhombi without
vertical edges.  All paths use steps $v_1,v_2,v_3$ and have the same
endpoints as $L$.  They may agree along part of their length.

The definition of $a_j$ is independent of~$t$.  For each list choose
$j$ of the $t+1$ gap positions.  At every unused position repeat the
current path.  Between successive gaps insert the unique strip over
their common path, translating everything above it up by one unit.
This inverts the construction.  Since each nonempty gap contains at
least one tile, we obtain
\begin{equation}\label{eq:tilingpoly}
 N_w(t)\,=\,\sum_{j=0}^{2d}a_j\binom{t+1}{j}\ts.
\end{equation}
For $j=2d$, each gap in the list consists of a single rhombus.
Its lower and upper paths agree except for a pair of steps
$ij$ and $ji$, respectively, with $i<j$.  Conversely, every sequence of moves from
$L$ to $H$ gives one such list.  Thus $a_{2d}$ equals~\eqref{eq:shuffle}.
Taking $2d$ forward differences in~\eqref{eq:tilingpoly}
proves~\eqref{eq:difference}.

\begin{proof}[Proof of Theorem~\ref{thm:tiles}]
Compute $N_w(t)$ for $t=1,\ldots,2d+1$.  By~\eqref{eq:difference},
division by $\binom{2d}{d}$ and an exact integer square root recover
$r(w)$ from these values.  Each polygon has perimeter $4n+2t$, so
the queries have polynomial size even in unary.  The counts have
polynomial bit length by the membership argument below.  Thus the
reduction takes polynomial time, proving $\PP$-hardness by
Theorem~\ref{thm:main}.

For the assertion about rotations, take the four directions
$-54^\circ,-18^\circ,54^\circ,90^\circ$.  The six rhombi have just the
two stated shapes.  Every tile direction occurs on the boundary.
Indeed, starting at an edge, follow opposite parallel edges so that the
coordinate normal to the edges strictly increases.  This process ends
at a boundary edge.  Thus allowing rotations introduces no further
orientations in the constructed polygons.

Finally, a polygon of perimeter $p$ contains $O(p^2)$ tiles, since their
areas are bounded below by a positive constant.  For the two rotatable
shapes, fix one boundary edge as reference.  All directions differ from
it by multiples of $36^\circ$, since the tiles are connected across edges.
In either model, relative to a boundary vertex, every vertex is a sum of
$O(p^2)$ steps from a fixed finite set.  Its coordinates have polynomial
bit length in a fixed algebraic number field.  Guess a sorted list of tiles
with vertices in lexicographic order.  Write each coordinate in a fixed
basis over $\mathbb Q$ using reduced fractions with positive denominators.  Containment, disjointness of interiors and equality of
total area with the polygon area can all be checked in polynomial time.
This gives one accepting computation per tiling, proving membership
in~$\PP$.
\end{proof}

\bigskip
{\color{blue}
\subsection*{AI disclaimer}
Except for this disclaimer, the original version of this paper was
written by ChatGPT-6 Pro in response to a series of well chosen prompts.
The author made no mathematical contribution to the paper, 
made no effort to check the validity of the results, 
and takes no credit for obtaining them.
}
\end{document}